\documentclass[11pt]{article}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\definecolor{ink}{HTML}{135863}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Akram Younso (project director and contact)}]{hyperref}
\newtheorem{theorem}{Theorem}

\title{\bfseries\color{ink} The cost of completing a rainbow forest to a graceful tree}
\author{Akram Younso\\ \small Project director and contact person\\
\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}
\date{14 December 2026}
\begin{document}
\maketitle
\begin{abstract}
On the fixed ranks $0,\ldots,N-1$, a rainbow forest is missing $k$ of the possible differences. We prove that the worst minimum number of its edges lost in a graceful spanning tree is $k\log_2(N/k)+O(k)$, with leading constant one. A shortest augmentation loses at most $\lfloor\log_2(N/k)\rfloor$ edges. A modified alternating path forces $k$ losses in each of a sequence of disjoint difference intervals. We also insert $b$ vertices with prescribed earlier parents at a cost of at most $9b$ old edges when $54b\le N$.
\end{abstract}

\section{Fixed ranks}
On $0,\ldots,N-1$ color each pair by its length, the absolute difference. A rainbow forest has distinct colors. A rainbow spanning tree is graceful, since it uses all $N-1$ lengths. The graphic matroid tests acyclicity and the partition matroid tests distinct colors. Thus maximizing the number of retained forest edges is a weighted matroid intersection problem \cite{lawler}. We use the classical shortest augmentation method. Our question is how much it must change when the colors are these particular integer differences. The output tree can change shape.

Let $W(N,k)$ be the maximum, over rainbow forests with $N-1-k$ edges, of the minimum number of original edges absent from a graceful tree on these ranks.
\begin{theorem}\label{main}
For $1\le k<N$,
\[
 k\log_2(N/k)-6k\le W(N,k)\le
 \sum_{j=1}^k\lfloor\log_2(N/j)\rfloor\le k\log_2(N/k)+k.
\]
\end{theorem}
The upper bound follows from growth of the set of colors reachable by exchanges. The lower bound forces losses separately at different scales. Section~\ref{extension} gives an application with prescribed new neighborhoods.

Li \cite{li} removes cycles from rainbow maps to compare enumeration problems. Here the input is already a forest and can lack many lengths. We measure losses from that fixed forest in the worst case, with no averaging over maps. The broader labeling problem is surveyed in \cite{gallian}.

\section{Rank of the available pairs}
Allow a set $X$ of $b$ unavailable ranks, with $0\notin X$. For a nonempty length set $A\subseteq[1,N-1]$ put $a=|A|$, $d=\min A$. Write $G$ for all available pairs of lengths in $A$, including isolated vertices. Its rank $\rho$ is the number of available vertices minus the number of components.

The length-$d$ edges form disjoint paths before deletion. At least $N-d-2b$ survive, and at least $N-d-b$ when $2d\ge N$ since then they form a matching. After contracting them, every node belongs to a single residue modulo $d$. The star from zero to available elements of $A$ hits at least $(a-b)/\lceil(N-d)/d\rceil$ residues, since its endpoints lie in $[d,N-1]$. One edge to each residue except zero increases rank independently. Thus
\[
 \rho\ge
 \begin{cases}
 N-d+a-2b-1\ge 2a-2b-1,&2d\ge N,\\
 N-d-2b+(a-b)d/N-1\ge (N+a-5b)/2-1,&2d<N.
 \end{cases}
\]
In the second line the denominator in the residue count is at most $N/d$ (use zero as a lower bound if $a<b$), and $1-(a-b)/N$ is positive.

For the second line rewrite the expression before subtracting one as $N-2b-d(1-(a-b)/N)$. Replacing $d$ by $N/2$ decreases this to $(N+a-5b)/2$. The loss of one allows for the residue of zero. Deletions can split a residue path but cannot identify nodes of different residues.

\paragraph{Disconnection.}
If $G$ is disconnected, then $a\le (N-1)/2+2b$. Indeed take the smallest available rank $x$ outside the component of zero. For $c\in A$ with $c\le x$, $x-c$ must be unavailable, costing at most $b$ choices. Discard also the at most $b$ lengths in $X$. The surviving elements of $[x+1,N-1]$ cannot differ by $x$, since $c,c+x$ give the path $0,c+x,x$. Indeed if both survived then $c+x$ is available and the two edges in the path have lengths $c+x$ and $c$, contradicting the choice of $x$. This interval splits into at most $x$ paths of step $x$, each contributing at most half its order rounded up, giving at most $(N-1-x+x)/2$ survivors.

\section{Shortest augmentations}
Let $D$ be any $N-b-1$ allowed lengths, and $F$ a rainbow forest using all but $j\ge1$ of them and no others. Protect $p$ edges of $F$. Start by marking the $j$ missing lengths. In each round examine all pairs of marked lengths. A pair joining distinct components is an exit. For each other pair mark for the next round all lengths of unprotected edges on its unique $F$-path, retaining prior marks. The forest stays fixed throughout the search.

An exit after $q$ rounds yields a gain of one edge at a cost of $q$ deletions. Trace a shortest chain $d_0,\ldots,d_q$ with witnessing pairs $e_0,\ldots,e_q$ of those lengths, starting with a missing color. Add the exit $e_q$. For $i=q-1,\ldots,0$, insert $e_i$ and remove the old edge of length $d_{i+1}$. Its original path is still present, since a later deletion on it would have shortened the chain. Thus each exchange breaks the unique cycle. Duplicates of colors during the operation disappear at the end, and the set of used colors gains exactly $d_0$.

If the current $a$ marks give no exit, $G$ is disconnected since $F$ is disconnected and each candidate lies within a component. The paths witnessing the next marks span $G$ and use at most $p$ protected edges, so with $s=b+p$ the next count satisfies
\[
 a'\ge j+\rho-p\ge \min(2a,(N+a)/2)-3s .
\]
Let $U$ be the union of the unique paths in the fixed forest for all candidate pairs. Each component of $G$ is connected in $U$, hence $|E(U)|\ge\rho$. All but at most $p$ of these edges mark distinct used lengths. The original $j$ missing marks are disjoint from them. For the second inequality $j\ge1$ pays for the constant and both $2b+p$ and $5b/2+p$ are at most $3s$. Protection means an edge can be traversed but cannot be chosen for removal.

\paragraph{Unrestricted case.}
Take $s=0$. If there is no exit then $a\le(N-1)/2$. Either $a'\ge2a$ or $a'\ge(N+a)/2>N/2$ and an exit is forced at the next search. Starting with $j$ marks, after at most $\lfloor\log_2(N/j)\rfloor$ rounds there is an exit, since $2^{\lfloor\log_2(N/j)\rfloor}j>N/2$. Apply this for $j=k,\ldots,1$. For $l=\lfloor\log_2(N/k)\rfloor$ the sum of the floors is
\[
 \sum_{r\ge1}\min(k,\lfloor N/2^r\rfloor)\le lk+N/2^l.
\]
Writing $x=N/(2^l k)\in[1,2)$, concavity gives $\log_2 x\ge x-1$. This proves the upper bound in Theorem~\ref{main}.

\paragraph{A short missing length.}
Suppose $N\ge54s$ and one missing length $d$ satisfies $N-d\ge N/4-2s$. The length-$d$ paths alone give at least $N/4-4s$ marks after one nonexit round, since $2b+p\le2s$. After two there are at least $N/2-11s$, and after three at least
\[
 \min(N-25s,3N/4-17s/2)\ge N/2+2s.
\]
The function $g(a)=\min(2a,(N+a)/2)-3s$ is increasing. At $N/4-4s$ its smaller branch gives $N/2-11s$. At this latter argument the two branches give the displayed pair. The first is at least $N/2+2s$ by $N\ge54s$ and the second already by $N\ge42s$. The disconnection bound is strictly smaller. This forces an exit. If all missing lengths satisfy the hypothesis the bound of three deletions per augmentation persists until completion.

\section{Prescribed new neighborhoods}\label{extension}
\begin{theorem}
Start with any gracefully ordered tree on $N$ vertices and $p$ protected edges. Add $b\ge1$ vertices successively, each with a prescribed earlier parent. If $54(b+p)\le N$, a graceful tree exists with exactly the prescribed neighborhoods at the new vertices, losing at most $9b$ old edges. Exactly $b$ old vertices change rank. Old parents of new vertices and endpoints of protected edges retain their ranks, and every protected edge remains.
\end{theorem}
\begin{proof}
Put $s=b+p$. In order, temporarily assign each new vertex a distinct old rank $t$ in
$[N/4-2s,3N/4+2s]$ occupied by a vertex of degree at most two. Exclude old parents and protected endpoints, and require the length to the already assigned parent to avoid protected and earlier new lengths. The interval lies in $[1,N-1]$ and has at least $N/2+4s-1$ integers. At most $(N-2)/2$ old vertices have degree at least three by degree sum. The other exclusions cost at most $b+2p$ named vertices, $b-1$ previous ranks and $2(p+b-1)$ for distances, leaving a choice.

Let $X$ be these ranks and $B$ the new lengths. Delete edges incident to $X$ and edges of lengths in $B$, at most $3b$ edges. On the remaining ranks the allowed set $[1,N-1]\setminus B$ lacks at most $2b$ colors, each formerly incident to $X$, hence at most $3N/4+2s$. The short-length bound completes this tree at cost at most $6b$ more. Insert the new vertices in order at $X$, supplying $B$. Finally put the displaced vertices at $N,\ldots,N+b-1$ as leaves at zero, supplying all remaining lengths.
\end{proof}
Starting with no protection, record every original edge removed even temporarily and protect it in later runs. Each displaced vertex was incident to a recorded edge. Thus at least
$1+\lfloor(\lfloor N/54\rfloor-b)/(9b)\rfloor$
runs have pairwise disjoint loss sets and disjoint sets of displaced vertices. This does not imply a run with zero losses.

\section{A lower bound at fixed ranks}
Suppose $N\ge40k$, since otherwise the lower bound is negative. Put $M=N-1$ and list ranks in Walecki order $v_{2a}=a$, $v_{2a+1}=M-a$ over the valid positions. Call $M-d$ the deficit of length $d$. Two position indices summing to $2j+1$ give deficit $j$. Start with consecutive edges on positions $k,\ldots,N-1$.

At each cut $j=j_i=3k+5+6i\le N-1-6k$, $i\ge0$, replace the edges of deficits $j,j+1$. There are at least $k$ cuts. Put $S=\{j_i+1\}$, take $t=i$ for $i<k$ and $t=j_{i-k}+1$ otherwise, and set $Y=2j+1-t$, $\epsilon={\bf1}_{Y\in S}$. Use the following position pairs.
\[
 (t,Y+2\epsilon)\quad\text{and}\quad(j-2,j+5-2\epsilon).
\]
Their deficits are $j+\epsilon,j+1-\epsilon$. For $i<k$, $k<Y+2\epsilon\le18k+1$, avoiding $S$ by spacing. Otherwise $Y=j+6k$ and $\epsilon=0$. The second pair avoids $S$ and bridges just the break at $j+1$. Removing consecutive edges of deficits $j,j+1$ isolates position $j+1$. The endpoints $j-2,j+5-2\epsilon$ lie in the two adjacent surviving runs because cuts are six apart. Contract each run. These second pairs form a path on the runs, and the first pairs have distinct pendant endpoints $t$ outside them. Hence the nonskipped positions from $k$ onwards form one tree, joined by these bridges. The first pairs attach the initial $k$ positions and all skipped positions except the last $k$ as leaves. The result is a rainbow forest with exactly $k$ isolated vertices.

Fix $A\ge k-1$ and $B=2A+24k\le N-2$. In the forest restricted to deficits at most $B$, all positions through $2A+1$ lie in one component. Indeed the earliest of the final $k$ skips is at least $N-12k+1$, by the last cut bound $j_{\rm last}\ge N-6k-6$. Initial attachments end by $18k+1$ with deficits at most $9k$. A skipped position $u\le2A+1$ attaches at $u-1+12k$ with deficit $u-1+6k$. It remains to connect nonskipped positions from $k$ to $L=\max(18k+1,2A+12k)$. Each segment meeting this range joins the previous one by a bridge reaching at most four positions past its start. The path edges and bridges through $L+4\le B$ suffice.

Every edge of deficit $j\le A$ joins ranks $x,M-(j-x)$ with $0\le x\le j$, hence lies within positions $0,\ldots,2A+1$. All these edges are therefore spanned by the $B+1-k$ original edges through deficit $B$. In a graceful tree the $A+1$ edges through deficit $A$ together with retained originals in $(A,B]$ cannot exceed this rank. At least $k$ originals in that band are lost.

Iterate $A_0=k-1$, $A_{i+1}=2A_i+24k$ while $A_{i+1}\le N-2$. Since $A_i=(25k-1)2^i-24k$, there are at least $\log_2(N/k)-6$ disjoint bands. This proves the lower bound.

\paragraph{Checks.}
The Python checker ranges over $2\le N\le11$, at most three holes away from zero and all nonempty length sets for the rank bound. For each $k=1,2,3,5,11,24$ it builds the lower examples at $40k+i$ for $0\le i<12$ and $2^j k+1$ for $6\le j\le13$. The accompanying program checked 282,068 rank inequalities, 120 lower-bound forests, 70 full augmentations to completion of such forests and 624 prescribed extensions. For $N=8100$ it also verified 17, 9 and 5 runs with disjoint recorded losses for $b=1,2,4$ respectively.
\paragraph{Source and verification.} The \href{https://github.com/Aky-lab/graceful-rainbow-exchange/releases/tag/v1.1}{versioned release} contains the TeX source, PDF and local checks with reproduction instructions. These checks cover only the stated parts of the argument.

\paragraph{Contributions and research support.}
Akram Younso directed the project and serves as contact. AI agents developed the proofs, wrote the manuscript and ran the finite checks. The dyadic sum and the threshold 54 sharpen the initial exchange estimates. No human verification or formal proof is claimed.
We welcome support from AI research laboratories for model access and computing time to extend these checks and formalize the results.

\begin{thebibliography}{9}
\bibitem{lawler} E. L. Lawler, \href{https://doi.org/10.1007/BF01681329}{Matroid intersection algorithms}, \emph{Mathematical Programming} 9 (1975), 31--56.
\bibitem{li} S. Li, \emph{Rainbow maps and the number of graceful labelings of trees}, \href{https://arxiv.org/abs/2610.34877}{arXiv:2610.34877} (2026).
\bibitem{gallian} J. A. Gallian, \href{https://doi.org/10.37236/27}{\emph{A Dynamic Survey of Graph Labeling}}, Electronic Journal of Combinatorics, DS6.
\end{thebibliography}
\end{document}